%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{Sharp tensor-product bounds for XOR games at every output rank}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

%% file: preamble.tex
\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

%% file: abstract.tex
In an XOR sum the two players each see an entire tuple of
questions and can choose their signs jointly across games.
How large an advantage can vectors still have over signs?
If at least \(n\) factors each offer an advantage of at least
\(1+\delta\), for fixed \(0<\delta\le1/2\), the worst ratio tends
to \(\pi/2\) even with arbitrary additional factors.
More generally the limiting ratio of unrestricted to rank-\(k\)
scores is \(k/(\mathbb E\chi_k)^2\), where \(\chi_k\) is a standard
Gaussian length. The excess is at most
\(C\delta^{-1}\exp(-c\sqrt{\log(2+n)})\) uniformly in \(k\).

For powers of one real game the supremum equals the limit at
every even length. At odd lengths the excess for signs lies
between \(c/n\) and \(C\sqrt{\log(2+n)/n}\).
The proof uses random rotations with a shared bias to reduce
several unfavorable moments at once.

For a positive semidefinite factor over either the real or
the complex field, a measurement at one rank controls every higher
rank against any partner. At two fixed ranks we bound the
finite-size gap from the sharp ratio and identify the limiting
distribution of near extremizers.

%% file: manuscript.tex
\section{The advantage of a joint strategy}
\label{sec:strategy}

For a nonzero finite real matrix \(B\), let \(S_k(B)\) be the maximum of \(\sum B_{ij}\langle u_i,v_j\rangle\) over unit vectors in \(\mathbb R^k\). Write \(C=S_1\), \(S=\sup_k S_k\), \(R_k=S/S_k\) and \(R=R_1\). The unrestricted score \(S\) multiplies under tensor products. Joint signs on the row and column tuples can do better than tensor products of signs.

In an XOR game the two players each receive one index and
give a sign. The signed probability of each index pair is
a matrix entry. Its absolute value is the sampling probability,
and its sign specifies the desired product of the answers.
The bias is the probability of success minus the probability
of failure. Scaling the matrix does not change the ratio.
In the XOR sum, the players see their whole tuples of indices
and the target is the product of the individual targets.
Thus the matrix of the new game is the tensor product.
The two players can each choose any function of their own tuple.

Call a factor \emph{strong} at level \(\delta\) if its vector score
is at least \(1+\delta\) times its sign score.
Throughout, \(c,C\) in estimates denote positive absolute constants
which may change at each occurrence. The function \(C(B)\) always
denotes the sign score.

\input{sections/claim}

The remaining factors and the sizes of all matrices are arbitrary.
The constant \(\pi/2\) is sharp. More generally, if
\(\gamma_k=(\mathbb E\chi_k)^2/k\) for a standard real Gaussian
length \(\chi_k\), the same estimate holds for \(R_k\) with
\(1/\gamma_k\) in place of \(\pi/2\), uniformly in \(k\).
The hypothesis still tests the advantage over signs.

For powers \(B^{\otimes n}\) no strength condition is necessary.
At even lengths the supremum is exactly \(1/\gamma_k\).
At odd lengths we bound the excess by
\(C\sqrt{\log(2+n/k^2)/n}\).
For signs we construct examples with excess at least \(c/n\).
The matrix may change with the length. Individual powers can
stay well below this supremum.
The proofs appear in Sections~\ref{sec:uniform}--\ref{sec:phase}.

\textbf{Three letters suffice to see the difference.} Let \(B\) be the orthogonal projection in \(\mathbb R^3\) off the constants. Its diagonal entries are \(2/3\) and its other entries are \(-1/3\). For every \(n\ge1\),

\[ S_2(B^{\otimes n})=S(B^{\otimes n})=3^n,\qquad
 C(B^{\otimes n})=\tfrac89\,3^n .\]

Indeed, identify each index with a word on \(0,1,2\). Map a word to the third root of unity with exponent the sum of its letters, viewed as a real unit vector. Its mean in each letter is zero, so projection fixes both coordinates. For signs, take the value \(-1\) when that sum vanishes modulo three and \(+1\) otherwise. Its mean is \(1/3\), and subtracting this constant gives zero mean in every letter. Thus the projection retains \(8/9\) of its squared norm. No sign can retain more, since projecting in just the first letter already removes at least \(1/9\) on each three-point fiber. Cauchy-Schwarz gives the same upper bounds with different lists on the two sides.

\subsection{What is known about the two scores?}
Cleve, Slofstra, Unger and Upadhyay~\cite[Section 1.1 and Theorem 1]{arx0608146}
prove multiplicativity of the quantum bias and exhibit a failure
of classical multiplicativity. Their quantum identity gives the
numerator in our ratio. Ambainis~\cite{ambainis} studies winning
all the repeated games. Here only the parity of the wins and
losses affects the answer. Grothendieck's inequality bounds
the ratio by \(K_G\) at every length.

For positive semidefinite matrices, the projection formula
and the comparison with unrestricted rank are due to
Bri\"et, de Oliveira Filho and Vallentin~\cite{arx10111754,arx09105765}.
Their Theorem 2 in~\cite{arx09105765} improves the sign comparison
at finite input dimension. For the lower bound at two ranks,
the real construction goes back to Bri\"et, Buhrman and
Toner~\cite[Theorem 3]{bbt}.
Friedland and Lim~\cite[Proposition 5.6]{arx200307345} give
the sharp lower examples for comparison of two finite ranks.
We use the rounding error itself to handle arbitrary signed
partners and to study the geometry of near equality.

Xie and Zhang, Proposition 4.3 \cite{arx260814817} supply limiting moments at imaginary correlation. Our upper bound needs a rate and control of the spectral tail. A single scalar quadratic phase on each side gives the third-moment gap needed with arbitrary partners.
For repeated factors a shared random bias lets us control
many moments at once. The proof of this estimate is included
here and also used in our work on rank loss.

Jones and Malavolta, v2, Section 1.1 and their cubic perturbation of the Davie-Reeds game \cite{arx260330039} use nonzero cubic mass at near equality to improve a single game. Applying a single-game bound to each factor would miss joint sign strategies. Here the complement of the linear projection gets one penalty. A conditional sine estimate forces simultaneous nonlinearity in all blocks without controlling growing polynomial moments.

\subsection{Multiplication and rounding}
\textbf{Product normalization.} \(S(B\otimes A)=S(B)S(A)\). Indeed for a vector optimum of \(B\), let \(p_i,r_j\) be the norms of its row and column vector sums. Both lists sum to \(S(B)\). Add components \(\epsilon x_i,\epsilon y_j\) along a fresh common axis to the two vector lists, scaling each old component to preserve unit length. The quadratic term in the gain is nonpositive, so

\[2x^\top B y\le\sum_i p_i x_i^2+\sum_j r_j y_j^2.\]

Rescaling gives a bilinear contraction in the two weighted Euclidean norms. Zero weights force zero rows or columns. Tensoring the two contractions and summing over coordinates gives the upper bound, and tensoring optimizers gives equality.

For complex matrices use the real part of the objective and
\(u_i^*v_j\) as inner product. The same perturbation gives
\(2\operatorname{Re}(x^*By)\) on the left. Varying the common
phase of \(y\) and rescaling gives the complex contraction.

For any nonempty finite product \(P=\bigotimes_i B_i\), normalize \(S(B_i)=1\) and evaluate

\[ p_{i,m}=\sum_{ab}(B_i)_{ab}\langle u_a,v_b\rangle^m\]

at optimal unit vectors for that factor. Thus \(p_{i,1}=1\), \(|p_{i,m}|\le1\). The sign score of the product is at least

\[ \sum_{m\ {\rm odd}} h_m\prod_i p_{i,m},\qquad
 \frac2\pi\arcsin t=\sum_m h_m t^m.\]

For the formula, a common Gaussian hyperplane separates a pair of
unit vectors with probability equal to their angle divided by
\(\pi\). Apply this to the tensor products of the optimal vectors.
This holds also for independent random replacements of vector assignments in the factors, using their \textbf{expected} moments, by conditioning before hyperplane rounding. The \(h_m\) are nonnegative, sum to one and have \(h_1=2/\pi\). This already proves the upper bound for even powers using identical optimizers.
Moreover
\[
 h_{2j+1}=\frac{2}{\pi}\frac{\binom{2j}{j}}{4^j(2j+1)}
 =O((1+j)^{-3/2}).
\]
We will call the sequence of odd scores a \emph{profile}.

\textbf{Sharpness with identical factors.} For each \(d\) construct a finite matrix \(D_d\) with \(S(D_d)=1\) such that for every partner \(A\),

\[ C(D_d\otimes A)\le (2/\pi+o_d(1))S(A).\]

Partition the standard \(d\)-dimensional Gaussian law into finitely many cells and put \(z_i=\int_{\text{cell }i}x\,d\gamma_d(x)\). Use the Gram matrix of the \(z_i\). All signed sums of these vectors have norm at most \(\sqrt{2/\pi}\) by testing a unit direction. Thus the product sign score is at most \((2/\pi)S(A)\) by grouping the signs at each index of \(A\) into such a sum. The Gram matrix has vector score at least \((\sum_i\|z_i\|)^2/d\) by testing the normalized \(z_i\) and using the squared Frobenius norm of \(\sum_{z_i\ne0}z_i z_i^\top/\|z_i\|\). Zero cells may use any direction. With fine angular partitions \(\sum_i\|z_i\|\) approaches \(\mathbb E\|X\|\) for \(X\sim\gamma_d\), since the loss is bounded by the maximal angular cosine loss times this expectation. The expectation divided by \(\sqrt d\) tends to one by \(L^2\) convergence of \(\|X\|^2/d\) to one. Normalize to get the claim.

\section{Reducing a single moment at small cost}
The key difficulty is a negative product of odd moments close to
\(-1\). A replacement that suppresses one such product can afford
only a small loss at degree one. We first show how low cost forces
a long progression of nearly extremal scores if no replacement works.
The next two sections handle the remaining case, when nearly all scores
on that progression are positive.

Fix \(0<\epsilon<1/2\). For a normalized optimal profile \(q\) put
\[
 E_m(q)=\sum_{k\ge1}2^{-k}(1-q_{1+k(m-1)}).
 \tag{1}
\]

Let \(q\) be one factor profile and \(m\ge3\) odd. Assume \(E_m(q)>\epsilon\). For every \(0<s<1/2\) there is a random vector assignment with expected scores \(q'\) satisfying

\[ q'_1\ge1-s\Delta,\qquad |q'_m|\le1-\Delta,\qquad
 \Delta\ge \exp(-C\log^2(2/(s\epsilon))).\tag{2}\]

It is important that this does not depend on \(m\) or the matrix size. We first show that failure forces a long progression of scores near \(+1\) or alternating between both signs. Only the alternating case requires a nonlinear substitution.

Fix a target \(\eta\) for the last lower bound. Failure with the original assignment gives \(|q_m|>1-\eta\). Write \(\sigma=\operatorname{sgn}q_m\), \(d=m-1\), \(D_k=1-\sigma^k q_{1+kd}\). Then \(D_1<\eta\). For each integer \(k\ge1\) replace the inner product \(t\) by

\[ (1-1/m)t+\sigma^k t^{1+kd}/m\]

using direct sums of vector tensor powers, with the sign on the right. The first score loses \(D_k/m\). If \(J\) has the binomial law with parameters \(m,1/m\), the new \(m\)th score times \(\sigma\) is \(1-\mathbb E D_{1+kJ}\). Each of \(J=0,1,2,3\) has probability bounded below by an absolute positive constant. Thus the loss in \textbf{absolute} \(m\)th score from one is at least \(c\max(D_{1+k},D_{1+2k})\) using \(D_1<\eta\le1/2\) for the opposite sign. Failure implies

\[ \max(D_{1+k},D_{1+2k})\le C(\eta+D_k/s).\]

Every index up to \(K\) is reached from one by at most \(C\log(2K)\) steps \(k\mapsto 1+k\) or \(1+2k\). Backwards, subtract one at even indices and halve after subtracting one at odd indices. Hence

\[ \max_{k\le K}D_k\le\eta (C/s)^{C\log(2K)}.\]

Fix large \(C_0\) and small \(c_0\). Choose

\[ K=\lceil C_0(s\epsilon)^{-2}\rceil,\qquad
 \eta=\exp(-C\log^2(2/(s\epsilon))).\]

Increasing the constant in \(\eta\) makes the preceding bound smaller than \(c_0s\epsilon\). This contradicts \(E_m(q)>\epsilon\) if \(\sigma=1\), by summing the first \(K\) terms and bounding the tail by \(2^{1-K}\).

\subsection{Breaking alternating signs with one radius}\label{breaking-alternating-signs-with-one-radius}

We record the Gaussian identity used here and in the next section.
Give coordinate \(i\) a positive integer grade \(r_i\). Use
independent pairs of standard normals \(X_i,Y_i\) with correlations
\(t^{r_i}\), for \(-1\le t\le1\). Apply one standard Gaussian linear
form to the \(r_i\)th tensor powers of two unit vectors of inner
product \(t\) to obtain such a pair.
For products \(\psi_\alpha\) of orthonormal probabilists' Hermites,
\[
 \mathbb E[\psi_\alpha(X)\psi_\beta(Y)]
 ={\bf1}_{\alpha=\beta}\,t^{\sum_i r_i\alpha_i}.
\]
Compare coefficients in the expectation of
\(\exp(u X_i-u^2/2)\exp(v Y_i-v^2/2)\), which is
\(\exp(uvt^{r_i})\), and multiply over coordinates.
The exponent is the monomial's grade. For a unit vector field
the sums of squared Hermite coefficients at each grade form a
probability law. Its generating function is the expected inner
product of the field at \(X,Y\), by Parseval. Each input has
grade one unless specified otherwise.

Here is a quantitative substitute for the oscillatory phases of Xie and Zhang, Section 2 and Proposition 4.3 \cite{arx260814817}. We need only a gap at the third moment. For \(N\) independent standard normals let

\[ a=(\pi/(128N))^{1/3},\qquad
 \theta(X)=a(\|X\|^2-N)-\pi/48,\qquad
 u=(\cos\theta,\sin\theta),\quad v=(\cos\theta,-\sin\theta).\]

For \(z\)-correlated inputs \(X,Y\) put

\[ M_j(z)=\mathbb E\langle u(X),v(Y)\rangle^j
       =\sum_{k\ge0} w_{j,k} z^{2k}.\]

The series is even. Hermite expansion on tensor powers and Parseval give \(\sum |w_{j,k}|\le1\). Also

\[ \sum_k 2k |w_{j,k}|\le 4j^2 a^2 N\]

by Cauchy-Schwarz, since total squared gradient equals degree-weighted squared norm by differentiating the normalized Hermite basis (equivalently by Gaussian integration by parts), and the tensor power has derivative bounded by \(j\) times the derivative of the unit vector.

For integer \(b=1,3\), the continued expectation of \(\exp(ib(\theta(X)+\theta(Y)))\) at \(z=i\) is

\[ e^{-ib\pi/24}
 \left[e^{-2iba}(1-4iba-8b^2a^2)^{-1/2}\right]^N
 =\exp\left(i\pi(b^3-b)/24+O(N^{-1/3})\right).\]

Indeed diagonalizing \(X+Y,X-Y\) for real correlation gives the factor \(1-4iba-4b^2a^2(1-z^2)\) before continuation. For large \(N\) the branch near one applies throughout the closed disk, agreeing by analytic continuation and absolute summability at \(i\). The logarithm inside brackets has leading term \((16/3)i b^3 a^3\). The negative frequency gives its conjugate at \(i\). By \(\cos^3 y=(3\cos y+\cos(3y))/4\),

\[ M_1(i)=1+O(N^{-1/3}),\qquad M_3(i)=1/2+O(N^{-1/3}).\]

At each original vector \(w\) form the \(N\) independent Gaussian evaluations on \(w^{\otimes d/2}\), sharing the tensors across the game. Tensor \(w\) with \((\sqrt{1-1/m},u/\sqrt m)\) on the left and similarly with \(v\) on the right. At original inner product \(t\), the expected new \(\ell\)th power is

\[ t^\ell \mathbb E_{J_\ell} M_{J_\ell}(t^{d/2}),
 \qquad J_\ell\sim{\rm Bin}(\ell,1/m),\qquad M_0=1 .\]

Under \(\sigma=-1\) the first score uses \(\sum_k w_{1,k}q_{1+kd}\) in place of \(M_1(i)\). In the \(m\)th score the term \(J_m=3\) uses \(\sum_k w_{3,k}q_{m+kd}\) in place of \(-M_3(i)\). Each error is at most \(c_0s\epsilon+O(N^{1/3}/K)\) by the degree-weighted estimate (use the progression through \(K-1\) in the second comparison). Every other term has modulus at most one. Choose \(N=\lceil C_1 s^{-3}\rceil\), first taking \(C_1\) large, then \(c_0\) small and \(C_0\) large. The third moment term has modulus at most \(3/4\), and \(\Pr(J_m=3)\ge c>0\). Thus \(\Delta=c/4\) works since the first loss can be made at most \(s c/4\). This contradiction proves the replacement claim.

\section{A single construction for the entire circle}\label{a-single-construction-for-the-entire-circle}

Give independent ordinary normals two labels \(+\) and \(-\). The \textbf{charge} of a Hermite monomial is the sum of its orders on the plus coordinates minus the sum on the minus coordinates. Write \(T_z\) for the unitary multiplier \(z^{\rm charge}\) for \(|z|=1\). For a real vector-valued function \(U\) of unit length pointwise, let

\[ M_j(U,z)=\mathbb E\langle U^{\otimes j},T_z U^{\otimes j}\rangle .\]

This is the characteristic function of the charge under the squared Hermite masses, which sum to one. Tensor products within a power always use the \textbf{same} input. Tensor products between independent fields multiply these characteristic functions.

\begin{statementblock}{Lemma}{charge}{Dispersion of charges}

There is a sequence of even unit fields in finite dimensions such that the first power has charge zero with probability tending to one, whereas for every fixed \(j\ge2\) its charge satisfies

\[ M_j(U,z)\longrightarrow0\qquad (|z|=1,\ z\ne\pm1).\tag{3}\]

\end{statementblock}

Here even means unchanged on negating all coordinates. The convergence is uniform on closed subsets avoiding \(\pm1\). Thus the charge of every higher power becomes uniform modulo every fixed even period on the even residues. The fields may be taken polynomial before pointwise normalization.

\subsection{Two polynomials with exactly zero charge}\label{two-polynomials-with-exactly-zero-charge}

Take an integer \(l\ge2\), \(n=l^3\), \(s=1/(4l)\) and \(n\) independent pairs \((X_i,Y_i)\) of standard normals with labels plus and minus. Use a complex scalar \(W\) and a real vector \(V\) with one coordinate for each \(2l\)-element subset \(S\) of the sites:

\[ W=\prod_{i=1}^n\frac{1+i_{\rm c}s X_iY_i}{\sqrt{1+s^2}},
 \qquad
 V_S=\binom n{2l}^{-1/2}F_S,\qquad
 F_S=\binom{2l}{l}^{-1/2}
 \sum_{\substack{A\subset S\\|A|=l}}
 \prod_{a\in A}X_a\prod_{b\in S\setminus A}Y_b ,\]

where \(i_{\rm c}=\sqrt{-1}\). Each coordinate has charge zero. Orthogonality gives \(\mathbb E|W|^2=\mathbb E|V|^2=1\). Both lengths concentrate:

\[ \operatorname{Var}|W|^2+\operatorname{Var}|V|^2=O(1/l).\]

Indeed \(\mathbb E|W|^4=(1+8s^4/(1+s^2)^2)^n\). For independent uniform subsets \(S,T\) with intersection \(I\) of size \(r\), condition on all variables at \(I\). Integrating out \(S\setminus I\) first gives \(\mathbb E[F_S^2\mid I\text{ variables}]\le\prod_{a\in I}(X_a^2+Y_a^2)\). To see this, group by the monomial outside \(I\), use orthogonality there and Cauchy-Schwarz on each sum of products on \(I\). The sum of squared coefficients over the groups is one. The same bound applies to \(T\), independently given the intersection variables. Thus \(\mathbb E F_S^2 F_T^2\le8^r\). Averaging over the subsets gives

\[ \mathbb E|V|^4\le\mathbb E 8^r
 =\sum_{k=0}^{2l}7^k\binom{2l}k\frac{\binom{2l}k}{\binom nk}
 \le(1+14l/n)^{2l}=1+O(1/l).\]

\subsection{Their product has positive mass at charge two}\label{their-product-has-positive-mass-at-charge-two}

At one site multiply \(X\) or \(Y\) by \(1+i_{\rm c}sXY\) and project to degree one. This sends \(X\) to \(X+i_{\rm c}sY\) and \(Y\) to \(Y+i_{\rm c}sX\). In \(W F_S\) make these projections on \(S\), leaving the normalized factors off \(S\) unchanged. Retain just the words with \(l+1\) letters \(X\), of charge two. The norm of this projection is

\[ \sqrt{\frac{l}{l+1}}(1+s^2)^{-l}
 \left|\sum_{j=0}^{l-1}
    \binom{l+1}{j+1}\binom{l-1}{j}(i_{\rm c}s)^{2j+1}\right|.\]

Indeed for a fixed output word the starting word differs at \(j+1\) of its \(X\) positions and \(j\) of its \(Y\) positions. The ratio of successive term magnitudes is at most \(l^2s^2=1/16\). The first magnitude is \((l+1)s\ge1/4\), so this norm is bounded below by an absolute positive constant. Summing the weighted squares over \(S\) proves the same lower bound for the norm of the charge-two projection of \(WV\). Squared norms of its real and imaginary parts add since the projection preserves real functions.

\subsection{Passing to a unit field}\label{passing-to-a-unit-field}

Let \(Z=(1,\operatorname{Re}W,\operatorname{Im}W,V)\) and \(U=Z/|Z|\). The field is even. We have

\[ \|U-Z/\sqrt3\|_2+\|U^{\otimes2}-Z^{\otimes2}/3\|_2=O(l^{-1/2}),\]

since the pointwise distances are \(|1-|Z|/\sqrt3|\) and \(|1-|Z|^2/3|\). Thus the first charge is zero except for probability \(O(1/l)\). For every fixed \(j\ge2\) the law of charge in \(U^{\otimes j}\) assigns mass bounded below to \textbf{both} zero and two for large \(l\). Indeed retain the last \(j-2\) positions at the constant coordinate of \(Z\). This block differs in \(L^2\) by \(O_j(l^{-1/2})\) from \(3^{-j/2} Z^{\otimes2}\) since \(U_0=1/|Z|\) is bounded by one and approaches \(1/\sqrt3\) at this rate. Use the constant and the two \(WV\) blocks above.

Consequently for some \(c_j>0\) and all large \(l\),

\[ |M_j(U,z)|\le 1-c_j|1-z^2|^2 \qquad(j\ge2).\]

Square the modulus and retain the two indicated atoms in the deficit. Taking \(\lfloor\sqrt l\rfloor\) independent tensor factors gives the theorem by multiplication and the union bound.

\subsection{A quantitative residue test}\label{a-quantitative-residue-test}

For each \(D\ge4\) even and \(0<\epsilon<1/2\) there is an even unit field on finitely many Gaussian coordinates of grades \(1,D-1\) such that

\begin{itemize}
\tightlist
\item
  the probability that its grade is nonzero modulo \(D\) is at most \(\epsilon\),
\item
  the grade of its tensor square is within \(\epsilon\) in total variation of the uniform law on even residues modulo \(D\),
\item
  both grade distributions have mean at most \(C D^5\epsilon^{-1}\log^2(D/\epsilon)\).
\end{itemize}

Probabilities always refer to squared Hermite mass and \(C\) is absolute.

\textbf{Proof.} Take \(k=\lceil C_1 D^2\log(D/\epsilon)\rceil\) independent copies of \(U\) with \(l=\lceil C_2 k/\epsilon\rceil\), and tensor them. Grade agrees with charge modulo \(D\). The first bound is the union bound. For the second use \(|1-z^2|\ge c/D\) at \(D\)th roots other than \(\pm1\). The corresponding characteristic functions then have modulus at most \(\epsilon/D\) by the estimate at \(j=2\). Apply finite Fourier inversion.

The ordinary mean Hermite order equals the expected squared gradient by the Hermite expansion and Gaussian integration by parts. For \(W\) this mean is \(2ns^2/(1+s^2)\) and for \(V\) it is \(2l\). Normalizing \(Z\) cannot increase the gradient norm since \(|Z|\ge1\). Means add under independent tensor products of unit fields, and a pointwise tensor square costs at most four times the gradient energy. Multiplying by the largest grade gives \(O(Dkl)\), as claimed.

\input{sections/proof}

\textbf{Why positivity matters.} Even replacing the right side of the identity by its absolute value fails for general factors. Take a finite matrix with \(R>\pi/2\), as in the odd-power result in Section~\ref{odd-powers-have-at-least-an-inverse-linear-excess} at length one. Normalize its vector score to one and take a weighted direct sum with \([1]\) so that \(C(B)=2/\pi\) and \(S(B)=1\). This is possible because both scores add on direct sums. At any vector optimum some \(p_m\) with odd \(m>1\) is nonzero. Otherwise interpolate \(1/x\) at the finitely many positive squared inner products by a polynomial \(L(x)\). Then \(t=t^3L(t^2)\) on the entire list, including zero, contradicting \(p_1=1\). Hyperplane rounding on the tensor square gives \(\sum_m h_m p_m^2>2/\pi\). Hence \(b_1(B)=1\) while \(b_1(B\otimes B)>1\).

\section{Sharp product limits simultaneously in rank}
\label{sec:uniform}
\begin{statementblock}{Theorem}{limits}{Uniform limits}
Let \(\mathcal P(n,\delta)\) be the products with at least \(n\) factors satisfying \(R(B_i)\ge1+\delta\). The condition is on the advantage over \textbf{signs}, even when the output rank is larger. With the same range \(0<\delta\le1/2\), for every \(k\ge1\),

\[ 0\le\sup_{P\in\mathcal P(n,\delta)}R_k(P)-\frac1{\gamma_k}
 \le C\delta^{-1}\exp(-c\sqrt{\log(2+n)}).\]

For identical factors the supremum of \(R_k(B^{\otimes n})\) is exactly \(1/\gamma_k\) at even lengths and at most \(1/\gamma_k+C\sqrt{\log(2+n/k^2)/n}\) at all lengths. The constants are independent of \(k\). The odd-length lower \textbf{excess} proved below is for signs.
\end{statementblock}

Indeed the replacements in the arbitrary-partner proof produce one random vector assignment before any rounding. Its first expected score is at least \(1-x/4\), every tested higher score has modulus at most \(x/4\), and the untested hyperplane mass is at most \(x/4\). Use Gaussian projection to rank \(k\) on that same assignment. After dividing by \(\gamma_k\), the nonlinear coefficients are bounded by \(a_{1,j}=h_{2j+1}/\gamma_1\). Consequently \(b_k(P)\ge1-Cx\) simultaneously in rank. At even lengths all products of moments
are nonnegative. For general lengths of a repeated game
use (P2) in Section~\ref{sec:phase}. Invert these estimates
using \(\gamma_k\ge\gamma_1\) by concavity of square root applied
to the average of \(k\) normal squares. For errors too large
to invert directly use \(R_k\le R\le K_G\).

For sharpness take the finite positive semidefinite Gram witnesses \(D_d\) with \(S(D_d)=1\) and \(C(D_d)\to2/\pi\). The deviation theorem applied to the first copy, taking all other copies and any remaining partner as \(A\), gives \(b_k(D_d\otimes A)\to1\) uniformly in \(k,A\). These factors satisfy the sign threshold for all sufficiently large \(d\). Thus one sequence witnesses all the stated ceilings, even for variable lengths and ranks.

\section{Odd powers have at least an inverse-linear excess}\label{odd-powers-have-at-least-an-inverse-linear-excess}

\begin{statementblock}{Theorem}{odd}{Excess at odd lengths}

Write \(a_n=\sup_{B\ne0}R(B^{\otimes n})\). Then \(a_n>\pi/2\) at every odd \(n\), with

\[ \liminf_{n\to\infty,\ n\ {\rm odd}} n(2/\pi-1/a_n)>1/2000 .\]

\end{statementblock}

In particular the excess above \(\pi/2\) cannot decay exponentially. The matrix size is unrestricted.

The central choice is to penalize \textbf{every} direction outside degree one by the same negative multiplier. The term nonlinear in every block has weight of order \(1/n\). To profit from the other terms a sign would need nearly maximal linear mass conditionally in many blocks at once. A bounded sine test then forces positive mass into the very term we penalize.

\subsection{One Gaussian operator on each block}\label{one-gaussian-operator-on-each-block}

In dimension \(d\) with standard Gaussian probability let \(P\) project onto all linear forms. Set \(Q=P-r(I-P)\) for \(0<r<1\). On \(n\) independent Gaussian blocks let \(P_i\) denote the projection in block \(i\). Decompose by the commuting \(P_i\) into orthogonal projections \(J_k\) onto the patterns with exactly \(k\) nonlinear blocks, using \(I-P_i\) on these blocks and \(P_i\) elsewhere. Write \(T=J_n\), \(\lambda=\sqrt{2/\pi}\). For arbitrary signs \(f,g\), define

\[ X=\lambda^2-\langle f,Q^{\otimes n}g\rangle,\qquad
 A=X-r^n\langle Tf,Tg\rangle,\qquad
 D=\lambda^2-\langle J_0 f,J_0 g\rangle .\]

We always take \(n\) odd. For \(h=f,g\) write

\[ L_i=P_i h/\lambda,\qquad
 e_i=1-\|L_i\|_2^2,\qquad
 d_{ij}=\|(I-P_j)L_i\|_2^2 .\]

Conditionally on all other blocks \(L_i\) is centered normal of standard deviation \(s_i\le1\), by testing a sign against a unit linear form. In particular \(e_i=\mathbb E(1-s_i^2)\ge0\). Subscripts \(h\) on these quantities are suppressed. By counting how many indices of each pattern are linear,

\[ \lambda^2-\|J_0 h\|_2^2
 =\frac{\lambda^2}{n}\sum_i e_i +\sum_{k=1}^{n-1}(1-k/n)\|J_k h\|_2^2,\qquad
 \lambda^2\sum_{ij}d_{ij}=\sum_{k=1}^{n-1} k(n-k)\|J_k h\|_2^2.\]

Average the first identity over \(h=f,g\) and add \(\|J_0(f-g)\|_2^2/2\) to obtain \(D\). To bound \(A\) from below, replace each \(1-k/n\) in that formula by \(1-k/n-r^k\). Indeed the omitted cross terms are bounded using twice the absolute inner product at most the sum of squared norms.

First let \(n\to\infty\) through odd integers and take \(r=(2n)^{-1/n}\). For all sufficiently large \(n\),

\[ r^k\le (1-k/n)(1-k/(3n))\qquad(0\le k\le n-1).\]

Compare logarithms at \(0,n-1\) and use concavity on the right. At \(n-1\) use \(r\ge3/4\). Also \(\max_{1\le k<n}r^k/(1-k/n)\) is at an endpoint by log convexity, so it is at most \(1-c(\log n)/n\) for an absolute \(c>0\). Consequently

\[ A\ge c(\log n)D/n,\qquad
 A\ge\frac{\lambda^2}{n}\operatorname{avg}_{h=f,g}
          \left(\sum_i e_i+\frac1{3n}\sum_{ij} d_{ij}\right). \tag{5}\]

\subsection{From conditional linear mass to simultaneous nonlinear mass}\label{from-conditional-linear-mass-to-simultaneous-nonlinear-mass}

Consider any sequence with \(nX\) bounded above, allowing dimension to vary. Then \(0\le nA\le nX+1/2=O(1)\), so \(D=o(1)\). The signs approach one another in \(L^2\). Indeed \(L=J_0 f/\|J_0 f\|_2\) is multilinear with \(\mathbb E hL\ge\lambda-D/\lambda\) for both signs since \(\|J_0 h\|_2\le\lambda\). Conditional on all but the first block \(L\) is normal with standard deviation \(s\) of second moment one. Thus \(\mathbb E|L|=\lambda\mathbb E s\le\lambda\), giving \(\mathbb E(s-1)^2\le2D/\lambda^2\). For fixed \(a>0\), \(\Pr(|L|\le a)\le O(D+a)\) by separating \(s<1/2\). Outside this event disagreement with the sign of \(L\) costs at least \(2a\) in \(|L|-hL\). Let \(D\to0\) and then \(a\downarrow0\).

Take the sign \(h\) with smaller bracket in (5). Put

\[ b(s)=2e^{-2s^2},\qquad V_i=\sin(2L_i)-b(1)L_i.\]

For every \(i,j\),

\[ \|P_j V_i\|_2\le 2\sqrt{d_{ij}}+2\sqrt{2(d_{ji}+e_j)} .\]

Indeed replace \(L_i\) inside the sine by \(L_{ij}=P_jL_i=P_i L_j\), at cost at most \(2\sqrt{d_{ij}}\). Conditionally off block \(j\), \(L_{ij}\) is normal of standard deviation \(s\). Gaussian integration by parts projects the sine to \(b(s)L_{ij}\). Since \(|s(b(s)-b(1))|\le2|s-1|\) by differentiation, the remaining cost is at most \(2\|s-1\|_2\). The conditional reverse triangle inequality gives \(\|s-s_j\|_2\le\sqrt{d_{ji}}\), and \(\|s_j-1\|_2\le\sqrt{e_j}\). This also works for \(i=j\).

By commuting projections and averaging,

\[ \min_i\|(I-T)V_i\|_2^2
 \le \frac1n\sum_{i,j}\|P_j V_i\|_2^2
 \le 16\sum_j e_j+\frac{24}n\sum_{i,j}d_{ij}
 \le 72 nA/\lambda^2 .\]

Choose a minimizing \(i\). Since \(\|P_i h\|_2\ge\|J_0h\|_2\to\lambda\), we have \(s_i\to1\) in \(L^2\), and \(\mathbb E h L_i=\lambda\mathbb E s_i^2\to\lambda\). As before \(h\) agrees with \(\operatorname{sgn} L_i\) with probability tending to one. Therefore, for standard normal \(Z\),

\[
\begin{aligned}
 \|V_i\|_2^2 &\to v^2=(1-e^{-8})/2-4e^{-4}<1/2,\\
 \langle h,V_i\rangle &\to
 \rho=\mathbb E[\operatorname{sgn}(Z)\sin(2Z)]-\lambda b(1)\\
 &\phantom{\to\rho}=\lambda e^{-2}\int_0^2(e^{u^2/2}-1)\,du .
\end{aligned}
\]

For the last formula, Gaussian integration by parts gives \(H'(u)=\lambda-uH(u)\) for \(H(u)=\mathbb E[\operatorname{sgn}(Z)\sin(uZ)]\).

Now \(nX=nA+\|Th\|_2^2/2+o(1)\) since \(\|f-g\|_2=o(1)\). Hence

\[ \rho\le v\|Th\|_2+\sqrt{72nA}/\lambda+o(1)
 \le\sqrt{(2v^2+72/\lambda^2)(nA+\|Th\|_2^2/2)}+o(1).\]

In particular \(\liminf nX\ge\rho^2/(2v^2+72/\lambda^2)>1/2000\). For example use \(e^2<15/2\), \(\pi<22/7\) and the first three positive terms of the integral, \(4/3+4/5+8/21\).

For each \textbf{fixed} odd \(n\), instead let \(r\downarrow0\). For sufficiently small \(r\), \(A\ge D/2\) by the same pattern count, also when \(n=1\). If some sequence had \(X<\rho^2 r^n\) then \(D=O(r^n)\), so \(f,g\) again approach one another. All \(e_i,d_{ij}\) tend to zero by the two identities. The sine test gives \(\liminf\|Th\|_2\ge\rho/v\) and thus \(\liminf X/r^n\ge\rho^2/v^2\), a contradiction.

\subsection{Return to finite identical factors}\label{return-to-finite-identical-factors}

For a finite Gaussian partition \((E_a)\) set \(B_{ab}=\langle{\bf1}_{E_a},Q{\bf1}_{E_b}\rangle\). Any sign pair for \(B^{\otimes n}\) is a pair of signs constant on product cells. For the single-factor vector test take \(x/\|x\|\). Its squared linear mass is \((\mathbb E\|X_0\|)^2/d\to1\) for a standard vector \(X_0\) by rotational symmetry and concentration of \(\|X_0\|^2/d\) in \(L^2\). The cost from the complement is at most the remaining mass. Approximate this direction by unit vectors on a finite angular partition, with vanishing loss by \(L^2\) contraction. For each fixed \(n\) the resulting power has vector score at least \(1-o_d(1)\) by tensoring. Thus \(1/a_n\) is at most the supremum of the Gaussian sign payoffs over all dimensions. The uniform bounds above give the claimed finite-matrix results.

\section{A common phase for repeated factors}
\label{sec:phase}
Write \(p_k=S_k/S\), \(\gamma_k=(\mathbb E\chi_k)^2/k\) and normalize the unrestricted value of each factor to one. Choose any optimal real vector assignments and let \(q_{i,h}\) be the score of factor \(i\) on the \(h\)th powers of their inner products. We use the Gaussian rounding series from the projection formula above, with linear mass \(\gamma_k\), cubic mass \(1/(2k)+O(k^{-2})\) and higher mass \(O(k^{-2})\). Randomized assignments in disjoint blocks will always be independent. A single Gaussian rounding of the tensor product uses products of the blocks\textquotesingle{} expected moments.

Here \(1-\gamma_k=1/(2k)+O(k^{-2})\) follows from Stirling's
formula applied to
\(\mathbb E\chi_k=\sqrt2\,\Gamma((k+1)/2)/\Gamma(k/2)\).
The displayed projection coefficients then give the cubic
and tail estimates by subtracting from one.

\begin{statementblock}{Theorem}{phase}{Cubic loss and repetition}
Let \(P\) be any product, and let \(I\) be any \(n\ge1\) positions with \(q_{i,3}\le0\). No condition is imposed on the remaining factors, and no repetition is required. Set \(E=\sum_{i\in I}(1+q_{i,3})\). Then

\[ k(1-p_k(P))\le\frac12+
 \min\left\{\frac12 e^{-E}, C k\sqrt{\frac{\log(2+n/k^2)}{n}}\right\}+O(1/k). \tag{P1}\]

For all real nonzero \(A,B\) and all ranks and lengths,

\[ \gamma_k-p_k(B^{\otimes n}\otimes A^{\otimes2})
 \le C\sqrt{\frac{\log(2+n/k^2)}{n}}.\tag{P2}\]
\end{statementblock}

In particular, if \(k\to\infty\) and \(n/k^2\to\infty\), the scaled loss is at most \(1/2+o(1)\) uniformly. Already at \(n\ge C_0 k^2\) for a sufficiently large absolute \(C_0\), full loss \(1-o(1)\) is impossible. This applies in particular if every selected factor itself has scaled loss at least \(1/2+C_1/k\) for a sufficiently large absolute \(C_1\), by applying the Gaussian projection to that factor alone.

In (P2) the same error applies to the excess of the reciprocal ratio over \(1/\gamma_k\), since \(p_k\) is bounded below by an absolute positive constant. Even multiplicities give zero upper error. The same estimate applies if every letter of odd multiplicity occurs at least \(n\) times, by grouping and using the largest odd integer at most \(n\).

These results give upper obstructions, without a matching construction at quadratic length.

There are two new ideas. Randomly reverse a block of rotations with a common bias. The first score is protected, and the phase of every troublesome higher score runs through an integer number of turns as the bias varies. We need only the phase accurately, however small the modulus becomes. If no degree is suitable for that block, one scalar substitution handles many degrees whose midpoints are also troublesome. The chosen degrees have no three-term arithmetic progression inside any dyadic interval. The convergence of its reciprocal sum is precisely what is needed to pay the first-score costs.

\subsection{Scalar substitutions and a common random phase}\label{scalar-substitutions-and-a-common-random-phase}

Take \(N\) sufficiently large, \(1\le T\le 10\log N\) and put

\[ z_0=T^{3/2}/\sqrt N,\qquad J\le (2\log N)^{10}.\]

All target degrees \(m\) and auxiliary degrees \(\ell\) below are odd in \([3,J]\). Consider \(N\) possibly different factors. Assume \(1+q_{i,\ell}\le T/N\) and \(1+q_{i,m}\le T/N\) on each. The same \(\ell\) can be used for many \(m\).

\textbf{Scalar substitution.} Suppose \(1-q_{i,m+\ell-1}\ge z_0\). Change the scalar product \(t\) to \((1-p)t-p t^\ell\) by a direct sum with a sign reversed. If \(0\le p\le1/m\), the probabilities of zero and one occurrences of the second summand in the \(m\)th power are bounded below by \(c\) and \(c m p\) respectively. The signed scores for these events are \(q_{i,m}\) and \(-q_{i,m+\ell-1}\). Thus the absolute score is at most \(1-c m p z_0\), and the first cost is at most \(p T/N\).

\textbf{Phase averaging.} Suppose instead

\[ 1-q_{i,2\ell-1}\le z_0,\qquad 1-q_{i,m+\ell-1}\le z_0 .\]

There is one randomized assignment with expected first cost \(O(\sqrt{T/N})\) which makes the expected \(m\)th scores \(O(N^{-1/2}(1+\log N)^C)\) simultaneously for every such \(m\). All constants are absolute.

Set \(d=\ell-1\) and

\[ L=\lfloor\sqrt N/T^{3/2}\rfloor,\qquad
 \nu=(NL)^{1/3}\asymp\sqrt{N/T},\qquad a^3=\pi/(8NL).\]

Use a uniform bias \(\theta\in[-1,1]\) common to the block. Independently at each factor conditional on \(\theta\), draw a sign \(\sigma\) with mean \(\theta\) and a fresh independent fair latent sign. Conditional on the latter being positive, draw amplitudes \(A_j\) for \(D=N^2\) labels independently and uniformly from \(0,2\). Conditional on negative, take every amplitude to be \(-1\). The actual amplitudes used are \(\sigma A_j\). Write \(M_3=\mathbb E A_1^3\) before the common reversal within a factor. For any signs \(\epsilon_j\) on \(m\) distinct labels put \(b=\sum\epsilon_j\), \(Y=\sum\epsilon_j A_j\). Then

\[ \mathbb E Y^3-b M_3=3(m-1)b/2 .\]

Indeed the conditional mean takes values \(\pm1\), so its third moment vanishes, and its expected product with the conditional second moment is \(1/2\).

Use the following rotation with this amplitude law. At factor \(i\) evaluate \(L\) independent standard Gaussian tensors on the \(d/2\) power of its input unit vector, using the same tensors for both sides. Write \(Z_{i,r}\) for the centered squared evaluations. Tensor the original product vector with the direct sum over labels \(j\) of

\[ D^{-1/2}(\cos\varphi_j,\ \pm\sin\varphi_j),\qquad
 \varphi_j=\sum_i(a\sigma_i A_{i,j}\sum_{r=1}^L Z_{i,r}-(8/3)L a^3\theta M_3),\]

using opposite signs on the two sides. Define

\[ W(u,x)=\sum_{j\ge0}(\mathbb E e^{iu(X^2-1)}\psi_{2j}(X))^2 x^j,\quad
 T_{i,h}(u)=\sum_{j\ge0}q_{i,h+jd}[x^j]W(u,x)^L\]

for \(X\) standard normal and orthonormal Hermites \(\psi_j\). Parseval bounds the absolute coefficient sum of \(W\) by one. Conditional on \(\theta\), the labels and the signs in the \(h\)th power of the added cosine average, the complex score is

\[ \prod_i e^{-(16/3)ibLa^3\theta M_3}\mathbb E_{\sigma,A}T_{i,h}(\sigma aY), \tag{P3}\]

where \(b,Y\) now use \(h\) labels with replacement. This follows from independence conditional on the bias and the Hermite formula at correlation \(t^{d/2}\). Repeated labels reuse their amplitude. Each conditional score has modulus at most one.

At \(h=1\) use \(u=\sigma aY\), \(w=Lu^2\) and \(e=\max_i(1+q_{i,\ell})\). We use the expansion

\[ T_{i,1}(u)=e^{(16/3)i L u^3}+O(Lu^4+e w+z_0 w^2+w^3).\]

Indeed the expansion of \(W\) below gives \(W(u,-1)=e^{(16/3)i u^3}+O(u^4)\). For \(w\le1\) the absolute mass of \(W^L\) at indices at least \(j\) is \(O(w^j)\) for \(j=1,2,3\). For one factor, approximate \(e^{iu(X^2-1)}\) by its Taylor polynomial through order \(j-1\) in \(u\) and square the \(L^2\) error after projection. In the product take a union bound over at most \(j\) contributing factors. Thus the first two nonconstant multipliers differ from evaluation at \(-1\) at costs \(O(e w)\) and \(O(z_0 w^2)\), and the rest cost \(O(w^3)\). Here \(i\) in a complex exponent denotes the imaginary unit. Averaging cancels the cubic phase against the deterministic correction. The loss is at most a constant times

\[ N(L^2a^6+La^4+e La^2+z_0 L^2a^4+L^3a^6)
 \lesssim \frac1N+\frac1\nu+\frac{T\nu}{N}+\frac{z_0\nu^2}N+\frac{\nu^3}{N^2}
 \lesssim \sqrt{T/N}.\]

At \(h=m\) define \(u_*=2ma\), \(w_*=Lu_*^2\). Both are \(O(N^{-1/2}(1+\log N)^C)\). Uniformly for \(|u|\le u_*\) the real part of \(T_{i,m}(u)/q_{i,m}\) is \(1+O(w_*)\) and its imaginary part is

\[ (16/3)Lu^3+O((T/N+z_0+|u|+w) L |u|^3). \tag{P4}\]

To verify the stronger imaginary error, expand in absolute coefficient norm

\[ W(u,x)=1-2u^2(1+x)-(8/3)iu^3(1+3x)+O(u^4).\]

This follows by Taylor expansion at orders zero and two in Hermite degree and Parseval on the remaining terms. The imaginary part of \(W-1\) costs \(O(|u|^3)\), its norm is \(O(u^2)\). The imaginary part of the binomial terms of order at least two in \(W^L\) therefore costs \(O(wL|u|^3)\). The linear term gives (P4) since \(q_{i,m+d}/q_{i,m}=-1+O(T/N+z_0)\) and \(|q_{i,m}|\ge1/2\).

For distinct labels write \(\mathbb E_A T_{i,m}(aY)=R_i+i I_i\) before the reversal. The reversed average is exactly \(R_i+i\theta I_i\). Thus, setting \(\beta=(16/3)L a^3\mathbb E Y^3\), we have

\[ R_i+i\theta I_i=R_i e^{i\theta\beta}
 +O\left((T/N+z_0+u_*+w_*) L u_*^3+(L u_*^3)^2\right).\]

Indeed \(R_i=q_{i,m}(1+O(w_*))\) and (P4) estimates \(I_i\). Both leading expressions have modulus at most one. Telescoping the product in (P3) incurs a total error \(O(N^{-1/2}(1+\log N)^C)\) since \(NLu_*^3=O(m^3)\). The main expression becomes

\[ \left(\prod_i R_i\right)\exp\left((16/3)i\theta NL a^3
 (\mathbb E Y^3-bM_3)\right)
 =\left(\prod_i R_i\right)e^{i\pi\theta(m-1)b}.\]

The real amplitudes \(R_i\) are independent of \(\theta\). The integral vanishes because \((m-1)b\) is a nonzero integer. Collisions cost at most \(m^2/(2D)\). This proves the phase assertion.

\subsection{Large degrees need only a constant reduction}\label{large-degrees-need-only-a-constant-reduction}

For a single target \(m=\ell\) of arbitrary odd size at least three, assume \(e=\max_i(1+q_{i,m})\le1/N\) and take \(T=1\). Suppose that all \(N\) factors satisfy \(1-q_{i,2m-1}\le1/\sqrt N\), or that they all satisfy the reverse inequality. A block gives

\[  1-Q_1\le C\left(\frac{e\sqrt N}{m}+\frac1{m^2\sqrt N}\right),\qquad
 |Q_m|\le1-c .\tag{P5}\]

In the second case use the scalar substitution at \(p=1/m\) on \(\lceil\sqrt N\rceil\) copies. In the first case use the same phase argument with \(a\) divided by \(\sqrt m\) and \(D=N^2m^2\). The first-cost formula gives the displayed estimate.

Condition on distinct labels and \(|b|\le 4\sqrt m\). Then \(\mathbb E|Y|^j\le C_j m^{j/2}\) for every fixed positive integer \(j\). Indeed subtract conditional means. The remaining summands are independent, centered and bounded, so in every even moment each contributing index occurs at least twice. The conditional mean sum has modulus \(|b|\). Consequently the argument for (P4) and the subsequent approximation of \(R_i+i\theta I_i\) apply with \(u_*\) replaced in the bounds by \(a\sqrt m=O(N^{-1/2})\), using moments instead of a pointwise estimate. For clarity, the real part error is \(O(w)\) for all real \(u\), and (P4) also holds for \(w>1\). To see this, telescope \(W^L-\overline W^L\) in absolute coefficient norm using \(\|W\|\le1\) and \(\|\operatorname{Im}W\|\le C|u|^3\). Thus the imaginary part costs \(O(L|u|^3)\) even there, which is absorbed by the \(w\) term of (P4).

The product approximation now costs \(O(N^{-1/2})\) and averaging the phase gives the factor

\[ \frac{\sin(\pi t)}{\pi t},\qquad t=\frac{(m-1)b}{m^{3/2}} .\]

This is bounded away from one in modulus whenever \(\sqrt m/2\le |b|\le4\sqrt m\), since \(|t|\ge1/3\). The event has probability at least \(1/8\). Indeed \(\mathbb E b^2=m\) and \(\mathbb E b^4\le3m^2\) give a lower probability \(3/16\) for \(|b|\ge\sqrt m/2\) by Cauchy-Schwarz, and the upper tail costs at most \(1/16\). Every other conditional score has modulus at most one, collisions included, and the collision probability is \(O(N^{-2})\). This proves (P5) without a stationary phase argument.

\subsection{Deductions}\label{deductions}

Set \(T=\max(1,\log(2+n/k^2))\). In particular \(e^{-T}/k\lesssim n^{-1/2}\). Bounded lengths can be covered by increasing the constants. In applying the two substitutions put \(N=\lfloor n/32\rfloor\), so the hypotheses on \(T\) hold.

For (P1) the original projection gives the first entry of the minimum. If \(E\ge T\) it already implies the second. Otherwise at least half the selected factors have \(1+q_{i,3}\le 2T/n\). At least a quarter of all selected factors lie on the same side of \(1-q_{i,5}=z_0\) and meet this cubic condition. Take \(m=\ell=3\). On the large side use the scalar change with \(p=1/3\) on \(\lceil C T/z_0\rceil\le N\) such copies, yielding absolute cubic at most \(e^{-T}\) at first cost \(O(T^2/(N z_0))=O(\sqrt{T/N})\). On the small side use two disjoint phase blocks of \(N\) factors, so the residual is \(O(N^{-1}(1+\log N)^C)=O(n^{-1/2})\). Untouched moments can only decrease the modulus. Apply Gaussian rounding and charge degrees above the cubic at their full mass \(O(k^{-2})\). This proves (P1).

For (P2), if \(k\ge n^{1/4}\) use (P1) when \(q_3\le0\), since \(k^{-2}\le n^{-1/2}\). Otherwise the original projection suffices, as the cubic is then nonnegative. For \(k<n^{1/4}\) we have \(T\asymp\log n\). It suffices to treat odd \(n\). Reserve at least half the copies of \(B\) unchanged. Denote the common profile by \(q\). Write \(J=\lceil(\log n)^8\rceil\), \(R=\lceil \sqrt n\log n\rceil\). Include a constant inner product \(r=1-1/\sqrt n\) as an additional tensor factor in the assignment, by using two fixed unit vectors of that inner product. This costs \(1/\sqrt n\) at degree one and makes every moment above \(R\) have modulus at most \(1/n\).

Only odd \(3\le m\le R\) with \(q_m<0\) and \(1+q_m\le 2T/n\) require a change. All other negative scores already have modulus at most \(e^{-T}\) from the reserve, and we use \textbf{pairs} of disjoint, identically distributed modified blocks of \(B\) for each operation, so no nonnegative product changes sign. The paired partner \(A^{\otimes2}\) is left untouched.

Let \(\mathcal A\) be the set of targeted degrees up to \(J\). We control them all at a total first cost \(O(\sqrt{T/n})\). If the set is empty this requires no operation.

\begin{itemize}
\tightlist
\item
  Suppose some \(\ell\in\mathcal A\) satisfies \(1-q_{2\ell-1}\le z_0\). For every \(m\in\mathcal A\) with \(1-q_{m+\ell-1}\le z_0\) the same pair of phase blocks works, giving a residual \(O(n^{-1/2})\) after pairing. For all remaining \(m\) use the scalar substitution with this same \(\ell\) and \(p=1/J\). Its per-copy attenuation is at least \(c z_0/J\). Thus \(\lceil C T J/z_0\rceil=o(n)\) copies suffice per block for residual at most \(e^{-T}\) at first cost \(O(T^2/(N z_0))\).
\item
  Otherwise \(1-q_{2s-1}\ge z_0\) for every \(s\in\mathcal A\). Make a graph on \(\mathcal A\) by joining distinct \(m,\ell\) when \(\ell/2\le m\le2\ell\) and \((m+\ell)/2\in\mathcal A\). Take any maximal independent set \(\mathcal D\). It covers every vertex by itself or a neighbor. For each \(\ell\in\mathcal D\) use the scalar substitution with \(p=1/(2\ell)\). At every covered target \(m\) the false sign costs at least \(z_0\) because \(m+\ell-1=2s-1\) for the midpoint \(s\). Thus \(\lceil C T/z_0\rceil\) copies give residual at most \(e^{-T}\) on the entire neighborhood including \(\ell\), at first cost \(O(T^2/(N z_0\ell))\). At most \(O(J(1+T/z_0))=o(n)\) copies are used. Crucially
\end{itemize}

\[ \sum_{\ell\in\mathcal D}\frac1\ell=O(1).\]

Indeed \(\mathcal D\) contains no nontrivial three-term arithmetic progression inside any interval \([2^j,2^{j+1})\), since its endpoints would be adjacent. The theorem of Bloom and Sisask~\cite{arx200703528} gives at most \(C 2^j/(1+j)^{1+c}\) such integers in this interval for an absolute \(c>0\). The sum converges. This is the only additive combinatorics input.

For \(J<m\le R\) use (P5) with \(N_m=\lfloor c_1 n/(m\log^2 n)\rfloor\), repeating independently \(2\lceil C_1\log n\rceil\) times to obtain residual at most \(1/n\). Here \(C_1\) is a sufficiently large absolute constant. Uniformly \(N_m\to\infty\) and \(e=1+q_m\le2T/n\le 1/N_m\). The repeated first costs total at most

\[ C n^{-1/2}(\log n)^2\sum_{m>J}m^{-3/2}=O(n^{-1/2}).\]

Again \(2\lceil C_1\log n\rceil\sum N_m\le n/4\) for small \(c_1\), so the length budget holds including the reserve and two phase blocks.

After independent random choices the expected moments above the first are bounded below by \(-O(n^{-1/2}+e^{-T})\). Their total weight is \(1-\gamma_k=O(1/k)\). The first cost is \(O(\sqrt{T/n})\). This proves (P2).

\section*{AI use declaration}
The author directed the research. OpenAI coding agents contributed
to the arguments, mathematical checks and exposition.
Independent model readers examined earlier versions of the proofs.
External peer review and formal verification remain outstanding.

%% file: sections/claim.tex
\begin{statementblock}{Theorem}{partners}{Many strong factors}

For any finite tensor product \(P\) of nonzero real matrices, if at least \(n\ge1\) factors have \(R(B_i)\ge 1+\delta\), \(0<\delta\le1/2\), then

\[ R(P)\le\frac\pi2+C\delta^{-1}\exp(-c\sqrt{\log(2+n)}).\]

\end{statementblock}

%% file: sections/proof.tex
\section{A strong factor can attenuate any odd moment}\label{sec:1}

Normalize a strong factor to vector value one and use an optimal profile \(q\). For every odd \(m\ge3\) and \(0<s<1/2\) there is a random vector assignment with expected profile \(q'\) such that

\[ q'_1\ge1-s\Delta,\quad |q'_m|\le1-\Delta,\qquad
 \Delta\ge\eta=\exp[-C\log^2(2m/(s\delta))]. \tag{4}\]

Here \(C\) is sufficiently large and absolute.

First, on every sufficiently long initial interval of odd indices the mean of \(1-q_j\) is at least \(\rho=c_0\delta^3\). Indeed the hyperplane test on tensor powers gives \(\sum_l h_l(1-q_{ul})\ge1-1/(1+\delta)\) for every odd \(u\). Truncate at \(M=\lceil C_0\delta^{-2}\rceil\) losing at most \(\delta/3\). For an interval through \(T\ge4M\), average over odd \(u\le T/M\). For each fixed \(l\le M\) the indices \(ul\) are distinct and within the interval, so the mean loss on the full interval is at least a constant times \(\delta/M\).

Suppose (4) fails. Put \(d=m-1\) and \(\epsilon=c_1s\rho\) for a sufficiently small absolute \(c_1\). Use an integer \(K=\lceil C_2(m/\epsilon)^8\rceil\) with \(C_2\) sufficiently large. By the progression argument at the start of this paper,

\[ 1-\sigma^k q_{1+kd}\le\eta(C_3/s)^{C_3\log(2K)}\le\epsilon
 \qquad(0\le k\le K)\]

for \(\sigma=\operatorname{sgn}q_m\). The alternating case is impossible by the same squared-radius test there with its accuracy parameter set to a fixed constant. Indeed it uses only \(O(s^{-2})\) terms with errors at most a sufficiently small constant times \(s\), and produces a fixed positive \(\Delta\).

For positive sign use the quantitative residue test at \(D=d\) and tolerance \(\epsilon\). When \(d=2\) take \(U=1\) as there is only one even residue. Write \(J_1,J_2\) for the grades drawn from the mass distributions of \(U,U^{\otimes2}\). Choose \(C_2\) so both means are at most \(\epsilon K\). Put \(N=\lfloor K/2\rfloor\) and let \(L\) be independent uniform on \(1,\ldots,N\).

At each original unit vector \(w\), use the new unit vector

\[ w\otimes
 \left(\sqrt{1-2/m},\ \frac{U(w)}{\sqrt m},\
                         \frac{w^{\otimes dL}}{\sqrt m}\right).\]

Draw \(L\) once for both sides. To evaluate \(U(w)\) use shared independent Gaussian tensors applied to the powers of \(w\) specified by the input grades of \(U\). Thus for the pair of fields at inner product \(t\) their expected inner product is \(\mathbb E t^{J_1}\) and the expected square is \(\mathbb E t^{J_2}\). The new first score loses at most \(C_4\epsilon\), since the shifts \(0,dL,J_1\) stay in the controlled progression except with probability at most \(2\epsilon\).

In the \(m\)th score the multinomial term taking the field twice and the last block once has weight \(\binom m2(m-2)m^{-3}(1-2/m)^{m-3}\) bounded below by an absolute positive constant. Its score is

\[ \mathbb E q_{m+J_2+dL}.\]

The index law is within \(O(\epsilon)\) in total variation of the uniform law on odd indices through \(dN\). Indeed replace \(m+J_2\) by its representative in \(\{1,3,\ldots,d-1\}\) and start \(L\) at zero. The shift of a uniform interval costs at most \((1+\mathbb E(m+J_2)/d)/N\). Replacing the resulting residue by a uniform one costs at most \(\epsilon\). Thus the term loses at least \(\rho/2\) by the initial-interval bound. Every other term has score in \([-1,1]\) by the same Hermite expansion. The all-constant term has fixed positive weight and score \(q_m\ge1-\epsilon\), so the total is also bounded away from minus one. Taking \(\Delta=c_5\rho\) for small fixed \(c_5\) contradicts failure of (4).

\subsection{Taking products}\label{taking-products}

Fix \(0<x<1/2\) and truncate the arcsine series after odd \(M\le C x^{-2}\) with remaining mass at most \(x/4\). Set \(H=\log(4/x)\) and \(s=x/(4M(H+1))\). Use disjoint groups of strong factors for the odd degrees \(m=3,\ldots,M\). At each degree apply (4) on fresh factors until their \(\Delta\) sum reaches \(H\). The cost in factors over all groups is at most

\[ M(1+H\exp[C\log^2(2M/(s\delta))])
 \le \exp[C'\log^2(2/(x\delta))] .\]

Their total first loss is at most \(x/4\), and each higher tested product has absolute value at most \(e^{-H}=x/4\). Use independent replacements, leave every unused factor unchanged and round the tensor product by a Gaussian hyperplane. This gives \(1/R(P)\ge2/\pi-x\) whenever the displayed number of strong factors is available. Taking \(x=C_6\delta^{-1}\exp(-c_6\sqrt{\log(2+n)})\) with \(c_6\) sufficiently small and \(C_6\) sufficiently large proves the theorem for small \(x\), using the ordinary Grothendieck inequality for the remaining range.

The argument also applies to \textbf{disjoint groups} each with the specified ratio by treating each group as one factor. In particular a product beating \(\pi/2\) by a fixed amount has only boundedly many disjoint subproducts with a fixed advantage over signs. A single arbitrary strong factor could still carry the original problem.

\subsection{One positive semidefinite factor and every output rank}\label{one-positive-semidefinite-factor-and-every-output-rank}

How close does a fixed factor come to forcing the benchmark against \textbf{every} partner? Write

\[ \gamma_k=\frac{(\mathbb E\chi_k)^2}{k},\qquad
 b_k(A)=\frac{S_k(A)}{\gamma_k S(A)},\qquad
 \gamma_1=\frac2\pi .\]

Here \(\chi_k\) is the length of a standard Gaussian in \(\mathbb R^k\). The benchmark \(\gamma_k\) is the first coefficient of Gaussian projection to dimension \(k\) followed by normalization.

\begin{statementblock}{Theorem}{positive}{A positive semidefinite factor}

Let \(B\) be a nonzero real positive semidefinite matrix. The partner \(A\) ranges over all nonzero finite real matrices, including rectangular ones. For each integer \(k\ge1\),

\[ \sup_A |b_k(B\otimes A)-1|=b_k(B)-1 .\]

Moreover, with \(\epsilon=b_1(B)-1\),

\[ 1-\frac{3\epsilon}{k+2}\le b_k(B\otimes A)
       \le b_k(B)\le1+\epsilon .\]

\end{statementblock}

In particular the joint supremum of the absolute deviation over all partners \textbf{and} ranks equals \(\epsilon\). A sequence of such factors with \(R(B)\to\pi/2\) therefore controls every output rank at once. Only the lower deviation can increase \(R_k\) beyond \(1/\gamma_k\), and that deviation is \(O(\epsilon/k)\).

\textbf{A ceiling for joint strategies.} Normalize \(S(A)=S(B)=1\). Write \(B_{ij}=\langle z_i,z_j\rangle\). For vectors \(u_i\) in dimension \(k\) the quadratic score is \(\|\sum_i z_i\otimes u_i\|^2\). Thus Cauchy-Schwarz shows that the two-list maximum equals the one-list maximum, both at rank \(k\) and at unrestricted rank. In any joint strategy replace the list at each row \(a\) of \(A\) by the single vector \(\sum_i z_i\otimes u_{ia}\) and do the same on the right. All these vectors have norm at most \(\sqrt{S_k(B)}\). The resulting score on \(A\) is exactly the original joint score. This proves the middle upper bound, since optimizing a bilinear form over unit balls or spheres gives the same value.

To compare \(S_k(B)\) with \(C(B)\) take a maximizing common list and apply the signs of its inner products with a uniform unit vector \(x\) in dimension \(k\). Project each sign function onto linear forms in \(x\). Its projection is \(k\mathbb E|x_1|\langle u_i,x\rangle\), with squared norm \(k(\mathbb E|x_1|)^2=\gamma_1/\gamma_k\) by independence of Gaussian length and direction. The discarded part contributes a nonnegative expected quadratic score. Thus \(C(B)\ge(\gamma_1/\gamma_k)S_k(B)\). This comparison alone gives no lower bound for a signed partner.

\textbf{A rounding on the partner.} The Gaussian projection formula of \href{https://arxiv.org/pdf/1011.1754}{Briet, de Oliveira Filho and Vallentin, Lemma 2.1} has the following normalization. For two standard Gaussian \(k\)-vectors with independent coordinate pairs of correlation \(t\),

\[ \mathbb E\left\langle\frac X{\|X\|},\frac Y{\|Y\|}\right\rangle
 =\gamma_k\sum_{j\ge0}a_{k,j}t^{2j+1},\qquad
 a_{k,j}=\frac{(1/2)_j^2}{j!\,(1+k/2)_j}.\]

Here \((x)_j\) is the rising factorial and \((x)_0=1\). For a direct derivation insert \(r^{-1}=\pi^{-1/2}\int_0^\infty s^{-1/2}e^{-sr^2}\,ds\) twice. The absolute integral is finite by \(|\langle X,Y\rangle|\le\|X\|\|Y\|\). Completing the square in each Gaussian pair gives

\[ \frac{kt}{\pi}\int_0^\infty\int_0^\infty
 \frac{(su)^{-1/2}\,ds\,du}
 {((1+2s)(1+2u)-4su t^2)^{1+k/2}}.\]

Expand in \(t^2\) and substitute \(2s/(1+2s)\) and \(2u/(1+2u)\). The coefficient of \(t^{2j+1}\) is \(k(1+k/2)_j\mathrm B(j+1/2,(k+1)/2)^2/(2\pi j!)\) with \(\mathrm B\) the beta function, giving the formula. At \(t=1\) monotone convergence gives total mass one after multiplication by \(\gamma_k\). For \(j\ge1\) we have

\[ 0<a_{k,j}\le\frac{3}{k+2}a_{1,j}.\]

Choose a common unrestricted optimal list for \(B\). Its odd scores \(p_m\) are nonnegative, because they are quadratic scores on tensor powers. Their linear score is one. Projecting this list to dimension \(k\) by a shared Gaussian matrix and normalizing gives

\[ 0\le E_k=\sum_{j\ge1}a_{k,j}p_{2j+1}\le b_k(B)-1,\qquad
 E_k\le\frac3{k+2}E_1\le\frac{3\epsilon}{k+2}.\]

The single-factor bound \(b_k(B)\ge1\) is \href{https://arxiv.org/pdf/0910.5765}{the positive semidefinite rank inequality, Theorem 1}. Keep the actual excess \(E_k\) before maximizing. Apply the same projection to the tensor vectors formed with any unrestricted optimal lists for \(A\). Each nonlinear summand now acquires the corresponding score of \(A\), which can be negative but has modulus at most one. Equivalently the kernel acting on the partner after summing over \(B\) and dividing by \(\gamma_k\) is

\[             t+\sum_{j\ge1}a_{k,j}p_{2j+1}t^{2j+1}.\]

Its distance from the linear kernel in absolute coefficient sum is exactly \(E_k\). Thus \(b_k(B\otimes A)\ge1-E_k\). Combining the estimates bounds the absolute deviation by \(b_k(B)-1\), attained at \(A=[1]\). Taking \(k=1\) as well attains the joint bound.

\subsection{What a measurement at any one rank guarantees}\label{what-a-measurement-at-any-one-rank-guarantees}

\begin{statementblock}{Theorem}{comparison}{Two ranks over either field}

Write \(h=1\) over \(\mathbb R\) and \(h=2\) over \(\mathbb C\). In the complex case maximize the real part of the score, using \(u_i^*v_j\) and complex matrix entries. Define \(\gamma_k=(\mathbb E\chi_{hk})^2/(hk)\) and \(b_k\) as above with these field-specific scores. For positive semidefinite \(B\) and \(1\le l\le k\),

\[ 1-\frac{2+hl}{2+hk}\big(b_l(B)-1\big)
 \ \le\ b_k(B\otimes A)\ \le\ b_k(B)\ \le\ b_l(B).\]

In either field \(\sup_A|b_k(B\otimes A)-1|=b_k(B)-1\).

\end{statementblock}

Thus a bound at complex rank two, for example, controls the lower deviation at rank \(k\) with coefficient \(3/(k+1)\), without any information about phases at rank one.

\textbf{Proof.} For \(Q\) the first \(l\) rows of a Haar orthogonal or unitary matrix of size \(k\), put \(F_x=Qx/\|Qx\|\) for unit \(x\). Set \(a=\mathbb E\|Qx\|\) and \(D_x=F_x-(k/l)aQx\). Conditional on \(Qx\), the mean of \(Qy\) is \((x^*y)Qx\) by symmetry on the perpendicular space. Consequently \(\mathbb E D_x^*Qy=0\) and

\[ \mathbb E F_x^*F_y=\frac{\gamma_l}{\gamma_k}x^*y+\mathbb E D_x^*D_y.\]

Indeed \(a=\mathbb E\chi_{hl}/\mathbb E\chi_{hk}\) by independence of Gaussian radius and direction. The second Gram matrix contributes nonnegatively to the score of a common maximizing list for \(B\), proving the last inequality. The earlier contraction of joint strategies works with adjoints, proving the middle inequality. Unrestricted multiplicativity also holds with adjoints by the weighted contraction proof, taking real parts and optimizing a common phase.

For complex inputs rotate the second vector to make the correlation real and nonnegative. The expected imaginary part of the projected inner product vanishes by conjugation. Apply the real formula in dimension \(2k\) and undo the phase. Thus in both cases the normalized projection kernel uses \(t|t|^{2j}\) with coefficients

\[ a_{k,j}=\frac{(1/2)_j^2}{j!\,(1+hk/2)_j},\qquad
 \frac{a_{k,j}}{a_{l,j}}\le\frac{2+hl}{2+hk}\quad(j\ge1).\]

Every corresponding score of \(B\) is nonnegative, since the tensor list uses \(j+1\) ordinary and \(j\) conjugated copies. Each partner score has modulus at most one after normalization. Thus the lower deviation is at most \(E_k\le(2+hl)E_l/(2+hk)\) with \(E_l\le b_l(B)-1\). Taking \(l=k\) and the scalar partner gives the exact supremum. Finally \(S_k(B)=S(B)\) for sufficiently large \(k\) and \(\gamma_k\to1\).

\subsection{Sharpness and the geometry forced at two finite ranks}\label{sharpness-and-the-geometry-forced-at-two-finite-ranks}

For every \(1\le l<k<\infty\) in either field,

\[ \sup_{0\ne B\succeq0}\frac{S_k(B)}{S_l(B)}
      =\frac{\gamma_k}{\gamma_l}.\]

\href{https://arxiv.org/pdf/2003.07345\#page=32}{Friedland and Lim, Proposition 5.6, (81) and (82)} give the lower bound and equality at unrestricted input rank. The Haar argument above gives the matching finite-rank upper bound. We quantify the obstruction to equality. Write \(B_{ij}=g_i^*g_j\). Hilbert-Schmidt duality gives

\[ \sqrt{S_k(B)}=\max_{\|T\|_{\rm HS}=1}\sum_i\|Tg_i\|.\]

Indeed positivity permits a common vector list and its score is \(\|\sum_i \overline{u_i}g_i^*\|_{\rm HS}^2\). In the dual pairing maximize first over the unit vectors.

\begin{statementblock}{Theorem}{gap}{A gap for finite matrices}

For any maximizing map \(T\) into \(\mathbb F^k\) place mass proportional to \(\|Tg_i\|\) on each line through \(x_i=Tg_i/\|Tg_i\|\), ignoring zeros. Let \(\mu\) be this probability law and \(p_i\) its masses after merging coincident lines. If \(B\) has size \(N\), we claim

\[ \frac{\gamma_k}{\gamma_l}-\frac{S_k(B)}{S_l(B)}
 \ \ge c_{k,l}\left(\sum_i p_i^2\right)^{1+l/(k-1)}
 \ \ge c_{k,l}N^{-1-l/(k-1)}\]

with \(c_{k,l}>0\) depending also on the field. Along any sequence approaching equality the lines must become uniformly distributed and \(TT^*\) must converge to \(I/k\).

\end{statementblock}

\textbf{Keeping the rounding error.} Vary \(T\) by left multiplication by \(I+\epsilon M\) for Hermitian \(M\), renormalizing its norm. Zero columns remain zero, so differentiation gives \(TT^*=\int xx^*\,d\mu(x)\). For a Haar matrix \(g\) with first \(l\) rows \(Q\), put \(u^2=l/k\), \(r^2=S_l(B)/S_k(B)\) and

\[ W=\frac{\sum_i F_{x_i}g_i^*}{\sqrt{S_k(B)}} .\]

Here the sum is over original columns, using arbitrary unit vectors for zero images. Then \(\|W\|_{\rm HS}\le r\) and the expected real inner product of \(W\) with \(QT\) is \(a\). Since \(\mathbb E\|QT\|_{\rm HS}^2=u^2\),

\[ \begin{aligned}
 r^2-\gamma_l/\gamma_k &\ge
 \mathbb E\|W-(a/u^2)QT\|_{\rm HS}^2
 \ge \mathbb E_g\left|\int f(gx)\,d\mu(x)\right|^2,\\
 f(x)&=x_1\overline{x_{l+1}}\,(s^{-1/2}-a/u^2),
 \quad s=\sum_{i=1}^l|x_i|^2 .
 \end{aligned}\]

For the second inequality multiply the difference on the right by \(T^*g^*\), a contraction, and keep entry \((1,l+1)\).

\textbf{Every frequency is detected.} Use the orthogonal spaces on lines of real harmonic degree \(2j\) or complex bidegree \((j,j)\). Let \(Z_j\) be their invariant reproducing kernels divided by their dimensions \(N_j\), so \(Z_j(x,x)=1\). Writing \(f_j\) for the corresponding projection, Haar averaging gives

\[ \mathbb E_g\left|\int f(gx)\,d\mu(x)\right|^2
 =\sum_{j\ge1}\|f_j\|_2^2 d_j,\qquad
 d_j=\iint Z_j(x,y)\,d\mu(x)d\mu(y)\ge0 .\]

Indeed the averaged product of two harmonic pieces, conjugating the second, is invariant, hence a function of \(|x^*y|^2\). At index \(j\) the invariant space is one-dimensional by orthogonalizing powers of this variable. Distinct indices therefore vanish and the diagonal fixes the coefficient. Truncation is valid by Jensen and Haar invariance.

Put \(A=hl/2\), \(B'=h(k-l)/2\), so \(s\) has beta law with these parameters. Test the \(j\)th projection against \(x_1\overline{x_{l+1}}P_{j-1}(s)\) where \(P_n\) is the shifted Jacobi polynomial for weight \(s^A(1-s)^{B'}\) in Rodrigues normalization. Conditioning on \(s\) gives two independent uniform directions. A lower degree monomial paired with this test integrates to zero unless it supplies the two required coordinates, then leaves a polynomial of degree below \(j-1\) against that weight. Thus the test lies entirely in the stated space. Its squared norm is comparable to \(1/j\) by the Jacobi norm formula. For \(j\ge2\) the absolute pairing with \(f\), up to a fixed positive factor, is

\[ \frac{(1/2)_{j-1}}{(j-1)!}
 \mathrm B(A+1/2,B'+j)\asymp j^{-A-1},\]

by integrating the Rodrigues formula by parts \(j-1\) times against \(s^{-1/2}\). For \(j=1\) the pairing is proportional to

\[ a\left(\frac{A+1}{A+B'+1}
     -\frac{A+1/2}{A+B'+1/2}\right)>0.\]

Consequently \(\|f_j\|_2^2\ge c j^{-hl-1}\) for every \(j\ge1\). In the equality limit all nonconstant harmonic moments vanish. Polynomial density on lines gives weak convergence to uniformity, and the second moment identity gives the assertion about \(T\).

\textbf{Counting lines.} Put \(D=h(k-1)\) and \(K_R=\sum_{j=0}^R N_j Z_j\). The dimensions satisfy \(N_j\asymp j^{D-1}\) for \(j\ge1\), by subtracting polynomial dimensions in consecutive harmonic levels. The nonnegative polynomial \(K_R^2/K_R(x,x)\) has integral one, diagonal comparable to \(R^D\) and degree at most \(2R\) in \(|x^*y|^2\). Its coefficient at \(Z_j\) is at most \(N_j\) by orthogonality and \(|Z_j|\le1\). Integration against \(\mu\) twice and retaining just coincident pairs therefore gives

\[ \sum_{j=1}^{2R} N_jd_j\ge K_R(x,x)\sum_i p_i^2-1 .\]

Choose \(R\) the ceiling of a sufficiently large constant times \((\sum p_i^2)^{-1/D}\). The right side is at least one, so \(r^2-\gamma_l/\gamma_k\ge c R^{-hl-D}\). Taking reciprocals proves the gap since \(r\le1\). We do not claim a matching rate in \(N\).